\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,needspace}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The cost of a final edge exchange after P\'osa rotations in cubic Cayley graphs},
 pdfauthor={Peiwei Wu and Qian Peng}, pdfkeywords={Hamiltonian paths, P\'osa rotations, path reconfiguration, cubic Cayley graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{The cost of a final edge exchange after P\'osa rotations\\in cubic Cayley graphs}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author.}\\
  \small The University of Melbourne}
\date{29 November 2026}

\begin{document}
\maketitle
\begin{abstract}
For every integer $t\geq 0$, we construct a Hamiltonian bipartite cubic
Cayley graph on $72t+156$ vertices and a path missing one vertex. If a
single exchange must make the path immediately extendible to the missing
vertex, its minimum size lies between $3t+2$ and $6t+13$, even when
arbitrary P\'osa rotations are allowed beforehand. If rotations are also
allowed after the exchange, the minimum exchange size is exactly two.
Any repair with an exchange of size $k$ and $s$ subsequent rotations
satisfies $k+s\geq 3t+2$. An explicit repair uses seven initial
rotations, a two-edge exchange, and $6t+13$ subsequent rotations.
The lower bound combines confinement of both endpoints with a signed
height function. The main results are formalized in Lean~4.
\end{abstract}

\section{Two ways to extend a prescribed path}
If a path misses just one vertex $v$, its endpoints determine whether it
can immediately be extended. P\'osa's rotation~\cite{posa} moves an
endpoint while preserving all vertices already visited. Even in a
Hamiltonian graph, all paths reachable by rotations from a given path
may have both endpoints outside the neighbourhood of $v$.
We ask how many edges of such a path must be replaced in one exchange
to expose $v$, and how the answer changes when rotations may follow the
exchange.

All graphs below are simple and undirected. In an ordering
$(x_0,\ldots,x_\ell)$ a right rotation at $x_i$, where $i<\ell-1$ and
$x_\ell x_i$ is an edge, reverses the suffix strictly after $x_i$.
A left rotation is defined by reversal. Write $\mathcal R(P)$ for the
paths reachable from $P$ by rotations at either end, including $P$
itself. We regard a path and its reversal as the same undirected path
and choose an orientation when specifying a move.

An ordering of $V(P)$ \emph{exposes} $v$ if it is a path with an endpoint
adjacent to $v$. For simple paths $R,Q$ on the same vertices, set
\[
 d_E(R,Q)=|E(R)\setminus E(Q)|=\tfrac12|E(R)\mathbin{\triangle} E(Q)|.
\]
An exchange from $R$ to $Q$ simultaneously replaces $d_E(R,Q)$ path
edges. Extension by the edge to $v$ is a separate final step. Define
\[
 \rho(P,v)=\min\{d_E(R,Q): R\in\mathcal R(P),\ V(Q)=V(P),\ Q\text{ exposes }v\},
\]
with value $+\infty$ if there is no such pair. This is the cost when
the exchange must expose $v$ immediately.

\Needspace{7\baselineskip}
\begin{theorem}\label{main}
For each integer $t\geq0$ there are a Hamiltonian bipartite cubic
Cayley graph $G$ on $n=72t+156$ vertices, a vertex $v$, and a path
$P$ spanning $G-v$ with the following properties.
\begin{enumerate}
\item The cost of a final exchange satisfies
\[
                 3t+2\leq \rho(P,v)\leq 6t+13.
\]
\item With arbitrary rotations before and after one exchange, the
minimum exchange size for completing $P$ is exactly two.
\item Any repair with an exchange of size at most $k$ and $s$
subsequent rotations satisfies $k+s\geq 3t+2$.
Seven initial rotations, a two-edge exchange and $6t+13$
subsequent rotations suffice.
\end{enumerate}
\end{theorem}

Thus a final exchange has linear cost in the order of the graph. Moving
the exchange earlier reduces its size to two, at the price of a linear
number of subsequent rotations. Both statements concern the same missing
vertex of the same prescribed path.

Shields~\cite{shields} studied endpoint rotations in Hamilton cycle
searches on cubic Cayley graphs. In the language of path reconfiguration,
a rotation is also called a backbite. Kazazi~\cite{kazazi} studied when
these moves connect the Hamiltonian paths of a graph. Here the relevant
paths span the punctured graph $G-v$, and the target consists of orders
that expose $v$. Our earlier work~\cite{previous} supplied a
sixty-vertex rooted path whose free end stays confined under rotations.
We use two copies of that path and vary the distance to the missing
vertex. Our technical preprint~\cite{archive} proved the lower bound $3t+1$
and gave the two-edge repair with $6t+13$ subsequent rotations,
implying a final-exchange upper bound of $6t+15$. Here
we sharpen the final-exchange bounds and prove that two is the least
possible exchange size when subsequent rotations are allowed.

\section{The Cayley graph and the prescribed path}\label{sec:host}

Fix an integer $t\geq 0$ and put $m=12t+26$. Let $a=(0\,1)$ and
$b=(0\,1\,2)$ in $S_3$. Write the vertices of $G_m$ as $(h,g)$ in
$(\mathbb Z/m\mathbb Z)\times S_3$. The three neighbours of $(h,g)$ are
\begin{equation}\label{eq:neighbours}
            (h,ga),\qquad (h+1,gb),\qquad (h-1,gb^{-1}).
\end{equation}
We use the same rule on $\mathbb Z\times S_3$ before reducing the
height modulo $m$. For numerical path descriptions we use the following
permutations in one-line notation, composing products from right to left.
\[
  (g_0,g_1,g_2,g_3,g_4,g_5)=(012,102,120,021,210,201).
\]
In particular $g_0=e$, $g_1=a$ and $g_5=b^{-1}$.

\begin{lemma}\label{lem:host}
$G_m$ is a connected, bipartite, cubic Cayley graph on $6m$ vertices
and has a Hamilton cycle.
\end{lemma}
\begin{proof}
The elements $A=(0,a)$, $B=(1,b)$ and $B^{-1}$ are distinct and
nonidentity. Their Cayley graph is therefore simple and cubic. The words
$B^3$ and $(AB)^2$ give $(3,e)$ and $(2,e)$, hence the subgroup they
generate contains $(1,e)$. Together with $A$ and $B$ this generates the
whole direct product. Since $m$ is even, height parity plus permutation
parity is a well-defined bipartition.

Retain all edges in the $B$-direction except those between heights $0$
and $1$. The result consists of six paths, one from $(1,g)$ to
$(0,gb^{m-1})$ for each $g$. Add the $A$-matching on each of those
two levels. Going up one path, across the matching at height
$0$, back down a second path and across the matching at height $1$
sends $g$ to $gb^{m-1}ab^{-(m-1)}a=gb^{2(m-1)}$. As
$m\equiv2\pmod3$, this permutation cycles through the three labels of
one parity. The intervening paths have the three opposite-parity
labels at height $1$. All six paths thus form one cycle.
\end{proof}

These hosts also appear as generalized Petersen graphs in
Kuzman~\cite[Theorem~4.7(ii)]{kuzman}, with parameter $p=m/2\equiv1\pmod3$.
Indeed, with $i$ taken modulo
$3m$, put $u_i=(i,b^i)$ and $w_i=(i,b^ia)$, reducing the height
modulo $m$. Since $3$ and $m$ are coprime, these are the two
permutation-parity classes. Equation~\eqref{eq:neighbours} gives edges
$u_i u_{i+1}$, $u_i w_i$, and $w_i w_{i+m-1}$. This identifies $G_m$
with $GP(3m,m-1)$.

\subsection{Two rooted paths}
Take the rooted path $F$ of Wu and Peng~\cite[Section~2]{previous} on
heights $0,\dots,9$. Write the code of $(h,g_i)$ as $6h+i$. In order
from its root $(0,e)$ to its free end, $F$ is
\[
\begin{aligned}
&0,1,9,16,14,23,24,25,33,40,43,51,58,56,48,\\
&47,38,30,31,39,46,49,57,59,50,42,41,32,34,37,\\
&45,52,55,54,53,44,36,35,26,28,21,13,12,11,2,\\
&4,7,15,22,20,29,27,19,18,17,8,10,3,5,6.
\end{aligned}
\]

\begin{lemma}\label{lem:room}
When only the free end of $F$ rotates, every reachable free end has all
three neighbours in $F$, even in the infinite strip.
\end{lemma}
\begin{proof}
Here is the finite calculation for the displayed word. Start with the set
containing $F$. For each unprocessed word $(x_0,\ldots,x_{59})$ in the
set, insert
\[
        (x_0,\ldots,x_i,x_{59},x_{58},\ldots,x_{i+1})
     \qquad
     (0\le i\le57,\;\;x_i\in N(x_{59})),
\]
where $N$ is given by~\eqref{eq:neighbours}, and mark the word as
processed. The calculation terminates after $30$ words and $60$
directed rotations. The last entries of these words form the set
\[
       \{6,11,15,16,18,20,23,28,30,39,42,44,51\}.
\]
Their heights lie between $1$ and $8$. Every neighbour therefore has
height between $0$ and $9$, all of whose vertices occur in $F$.
\end{proof}

We call this copy of $F$ the first room. The second room is $T(F)$, where
\[
           T(h,g)=(-12t-7-h,ga).
\]
The relation $aba=b^{-1}$ shows that $T$ is an involutory graph
automorphism interchanging upward and downward steps.

\subsection{Joining the roots}
Starting at $(0,e)$, step down and traverse $3t$ pairs of consecutive
levels, in decreasing height order. Within each pair the induced graph
is a $12$-cycle. In fact the steps horizontal, down, horizontal, up
return to the upper level with the label multiplied by
$ab^{-1}ab=b^2$. Three repetitions traverse all six labels on both
levels. If the entry into the upper level is $(h,g)$, remove the cycle
edge from this entry to $(h-1,gb^{-1})$ and traverse the remaining
eleven edges. A downward step from its last vertex reaches the next
upper level with label $gb^{-2}$. Let $S$ be the resulting word on
the $6t$ levels $-1$ through $-6t$, exclusive of the root. Its length
is $36t$. The initial downward step has label $b^{-1}$ and the $3t$
pairs multiply it by $b^{-6t}=e$. Thus entry into the next block
is at $(-6t-1,b^{-1})$. At $t=0$ this is the neighbour directly
below the root, and $S$ is the empty word.

The central block has six levels. For this block only, put
$j=-6t-1-h$ and encode $(h,g_i)$ by $6j+i$. Take the word $C$
\[
\begin{aligned}
&5,3,7,6,2,4,9,11,0,1,10,8,12,13,22,20,17,15,\\
&19,18,14,16,21,23,26,30,31,27,29,32,34,25,24,35,33 .
\end{aligned}
\]
Its first vertex is the specified entry and its last is the image of
the first under $T$. Checking consecutive entries
in~\eqref{eq:neighbours} gives a path. Its only missing vertex is
code $28$, namely $v=(-6t-5,g_4)$.

For a word $X$ let $X^{\rm rev}$ denote its reversal. The desired path is
the reduction modulo $m$ of the concatenation
\begin{equation}\label{eq:path-word}
       P=F^{\rm rev}\, M\, T(F),\qquad
       M=S\,C\,T(S^{\rm rev}).
\end{equation}
The first half of the construction supplies the joins up to $C$.
Reflection supplies the remaining joins since the last vertex of $C$
is the reflected first vertex. The five successive pieces occupy
disjoint sets of levels and contain respectively $60,36t,35,36t,60$
vertices. Together their levels lie in the $m$ consecutive integers
from $-12t-16$ to $9$. Reduction identifies none of these levels.
Thus $P$ is simple and spans $G_m-v$.

Figure~\ref{fig:blocks} shows how the length of the connecting path varies with $t$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(350,32)
\put(0,0){\framebox(70,32){\shortstack{$F^{\rm rev}$\\ $60$}}}
\put(70,0){\framebox(65,32){\shortstack{$S$\\ $36t$}}}
\put(135,0){\framebox(80,32){\shortstack{$C$\\ $35$ of $36$}}}
\put(215,0){\framebox(65,32){\shortstack{$T(S^{\rm rev})$\\ $36t$}}}
\put(280,0){\framebox(70,32){\shortstack{$T(F)$\\ $60$}}}
\end{picture}
\caption{The five blocks in path order, with their vertex counts. The
missing vertex lies on one of the six central levels. Reduction modulo
$m$ places the two outer blocks on consecutive intervals of heights.}
\label{fig:blocks}
\end{figure}

\begin{lemma}\label{lem:confine}
For every $R\in\mathcal R(P)$, both endpoints have least nonnegative
height in $\{0,\ldots,19\}$. The omitted vertex $v$ has height $6t+21$
in these coordinates.
\end{lemma}
\begin{proof}
Orient $P$ as in~\eqref{eq:path-word}. After any number of rotations
the ordering still has the form $F_1^{\rm rev}\,M\,T(F_2)$, where the
$F_i$ are reachable from $F$ by free-end rotations. Indeed, by
Lemma~\ref{lem:room}, every possible pivot for the moving end belongs
to its own copy of $F$. Reduction modulo $m$ preserves this property
because the three strip neighbours project onto the three quotient
neighbours. The rotation acts on that copy alone, even when its pivot
is the root. This proves the description by induction. The levels of
$F$ and $T(F)$ reduce to $0,\ldots,9$ and $10,\ldots,19$, respectively.
The representative $-6t-5$ of the missing height reduces to $6t+21$.
\end{proof}

\section{The cost of a final exchange}
For a nonempty path $R$, denote by $s_w(R)$ the sum of the values of a
weight $w$ at its endpoints, counting the endpoint of a singleton twice.

\begin{lemma}\label{lem:potential}
Let $R,Q$ be simple paths with the same nonempty vertex set. If
$w$ is integer-valued and $|w(x)+w(y)|\leq1$ on every graph edge $xy$,
then
\[
                      |s_w(R)-s_w(Q)|\leq 2d_E(R,Q).
\]
\end{lemma}
\begin{proof}
The sum of $w(x)+w(y)$ over edges $xy$ of $R$ equals
$2\sum_{x\in V(R)}w(x)-s_w(R)$. Subtract the corresponding identity
for $Q$. Common edges cancel. Each of the $2d_E(R,Q)$ remaining edges
contributes at most one in absolute value.
\end{proof}

\begin{proposition}\label{prop:lower}
If $R\in\mathcal R(P)$ and $Q$ is a path on $V(P)$ with an endpoint
adjacent to $v$, then $d_E(R,Q)\geq 3t+2$.
\end{proposition}
\begin{proof}
Along an upward edge $(h,g)\mapsto(h+1,gb)$ the product $gb^{-h}$
is constant until the height wraps around. This lets us distinguish the
reachable endpoints from other labels at the same height. Set $D(q)=2$
if $q=g_4$, $D(q)=1$ if $q$ is even, and $D(q)=0$ for the other odd
permutations.
For the least nonnegative representative $h$ of each height, define
\[
 f(h,g)=\max\bigl\{0,\min\{h-18+D(gb^{-h}),\,m-h\}\bigr\}.
\]
On a horizontal edge the two arguments of $D$ have opposite parity,
so their values differ by one. On an upward step from $h<m-1$, the
argument $gb^{-h}$ is unchanged. The two terms in the minimum
therefore change by at most one on either type of edge. On the step
across the height modulus the value at $m-1$ is at most one and the
value at $0$ is zero. Thus $f$ is $1$-Lipschitz on $G_m$.

At heights at most $16$ the function vanishes identically. By the
endpoint list in Lemma~\ref{lem:room}, the only possible endpoints
above height $16$ are in the reflected room. Those at height $17$ have
even labels, so $D=1$ there. Those at height $18$ have labels $g_1$
and $g_3$. Since $b^{-18}=e$, both labels have $D=0$. It follows
from Lemma~\ref{lem:confine} and its proof that $f$ vanishes at both
ends of every $R\in\mathcal R(P)$.

At $v=(6t+21,g_4)$ the correction is $2$ since $3\mid(6t+21)$.
Both terms in the minimum equal $6t+5$, so $f\geq 6t+4$ on every
neighbour of $v$. Give $f$ opposite signs on the two colour classes
to obtain $w$. For each edge $xy$ the absolute value of $w(x)+w(y)$
is the absolute difference of the $f$-values. We have $s_w(R)=0$,
and the $6m-1$ vertices of $Q$ give its endpoints the same colour.
Their contributions add in absolute value, one having magnitude at
least $6t+4$. Lemma~\ref{lem:potential} yields
$2d_E(R,Q)\geq 6t+4$.
\end{proof}

\section{Rotations after an exchange}\label{sec:postrotations}

Let $P$ and $v$ be as in Section~\ref{sec:host}.
Write $s_2(t)$ for the least number of rotations following an exchange of
at most two edges that suffice to expose $v$, with unrestricted rotations before the exchange.

\begin{theorem}\label{both}
For every $t\geq0$, seven rotations of $P$, one exchange removing two
edges and inserting two edges, and $13+6t$ further rotations expose $v$.
For any sequence consisting of arbitrary initial rotations, one exchange
of at most $k$ edges, and $s$ final rotations, exposure implies
\[
 k+s\geq 3t+2.
\]
Consequently $3t\leq s_2(t)\leq 13+6t$.
\end{theorem}

\begin{proof}
Encode a vertex of height $h$ and label $i$ by $6h+i$, taking
$0\leq h<m$. All endpoint and pivot codes below refer to the current
ordering, read from left to right. Rotate the left endpoint at the seven
successive pivots
\[
 14,\ 21,\ 31,\ 41,\ 43,\ 53,\ 46 .
\]
Delete the edges $\{48,56\},\{46,49\}$ and insert
$\{48,49\},\{39,46\}$. The reordered path has left endpoint $56$ and
the same junction with the middle word $M$. Starting from this ordering,
perform the following rotations, one column at a time:
\[
\setlength{\arraycolsep}{2.5pt}
\begin{array}{l|*{13}{r}}
 \text{end}&L&L&L&L&R&L&L&L&L&L&L&R&R\\
 \text{old endpoint}&56&66&75&78&109&76&83&88&99&102&112&104&109\\
 \text{pivot}&65&67&77&79&106&74&81&91&101&110&115&106&108
\end{array}
\]
The resulting word is $M^{\mathrm{rev}}W$, with $W$ ending in $116$.
To verify the table, keep $M$ as a single signed letter. Every pivot
lies in one of the two rooted paths, so the successive reversals require
only their two orderings and the orientation of $M$.

We now move the $t$ six-level blocks at the start of
$M^{\mathrm{rev}}$ past the left endpoint. Each block consists of three
twelve-vertex slices. If the current ordering has the form
\[
 a\,U\,x\,y\,V\,b\,J\,z
\]
with first slice $a\,U\,x\,y\,V\,b$, a right rotation at $x$ using
$zx$, followed by a left rotation at $b$ using $ab$, gives
\[
 J\,z\,x\,U^{\mathrm{rev}}\,a\,b\,V^{\mathrm{rev}}\,y.
\]
The next unprocessed slice, when present, now begins the word $J$.
The new right endpoint is $y$. For block $j$, add $36j$ to every code in the following array:
\[
\begin{array}{c|rrrrr}
 \text{slice}&z&a&x&y&b\\ \hline
 1&116&123&125&126&130\\
 2&126&133&134&143&141\\
 3&143&148&144&152&151
\end{array}
\]
The neighbour rule verifies $zx$ and $ab$ in each row. The first and
last entries of the slice are $a,b$, and $y$ immediately follows $x$.
Translation by six levels preserves these relations. Since the last new
right endpoint $152+36j$ equals $116+36(j+1)$, induction crosses all
$t$ blocks in $6t$ rotations. What remains at the left end is the central
vertex of code $123+36t$, adjacent to $v$ of code $130+36t$. This also
covers $t=0$, when the thirteen room rotations already expose $v$.
Prepending $v$ gives a Hamilton path.

Finally let $R$ be the path just before the exchange and $Q$ the
exposed path after the last rotation. Because $d_E$ is half a symmetric-difference
distance, it satisfies the triangle inequality. A rotation changes at most one
undirected edge, so the triangle inequality gives $d_E(R,Q)\leq k+s$.
Proposition~\ref{prop:lower} applies to this pair and yields $3t+2\leq k+s$.
\end{proof}

\begin{corollary}\label{cor:minexchange}
For every $t\geq0$, the minimum single-exchange size allowing completion
of $P$ with arbitrarily many rotations on either side is two.
\end{corollary}

\begin{proof}
We use the odd-order bipartite case of Kazazi's observation that a
one-edge flip preserves the rotation component~\cite[Section~1]{kazazi}.
In a bipartite graph the endpoints $u,v'$ of a path of odd order lie in
the same colour class. Consider such a path with one edge $xy$ removed,
oriented so that its two components run from $u$ to $x$ and from $y$
to $v'$. A replacement edge producing a path on the same vertices must
join an endpoint of one component to an endpoint of the other.
Reinserting $xy$ restores the original path. Joining $u$ to $y$ or $x$
to $v'$ gives a P\'osa rotation up to reversal. The final possibility
$uv'$ is excluded by bipartiteness. This argument also covers a
singleton component, when two of the listed choices coincide.

Every rotation preserves the odd order $72t+155$ of $P$. Thus an
exchange of at most one edge, even between two sequences of rotations,
stays in its undirected rotation component. An exposed path in this component would give a final exchange of
cost zero, contradicting Proposition~\ref{prop:lower}. Theorem~\ref{both}
attains two.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
It remains to sharpen the upper bound on $\rho$. Adding the exchange size
to the subsequent rotation count gives $6t+15$ before accounting for
cancellations in the initial part of the schedule.
Let $R$ be the ordering after seven rotations. Let $H=M^{\rm rev}W$
be the ordering after the exchange and the thirteen room rotations. The
two rooted paths in $R$ contain $118$ internal edges. Of the $119$
edges in $W$, exactly $106$ belong to those paths. The room edges of $R$
missing from $W$ are precisely
\[
\begin{gathered}
 (46,49),\ (48,56),\ (65,66),\ (67,75),\ (74,83),\ (76,79),\\
 (77,78),\ (81,88),\ (91,99),\ (101,102),\ (108,116),\ (110,112).
\end{gathered}
\]
Here each pair denotes an undirected edge in the code $6h+i$.
Reversing $M$ preserves all its internal edges. Its junction with
the vertex of code $0$ is present in both paths, so at most one other
junction of $R$ is lost. Hence $d_E(R,H)\leq 12+1$. The remaining
$6t$ rotations change at most $6t$ more edges. Their exposed output
therefore lies at distance at most $6t+13$ from $R$.
\end{proof}

The exact value of $\rho(P,v)$ for this family remains open, as does
the least number of post-exchange rotations at budget two. Does the
ratio $\rho(P,v)/t$ converge as $t\to\infty$?
Theorem~\ref{main} places any limit between three and six.

\paragraph{Formal verification.}
The Lean~4 development for this manuscript identifies the Cayley
generators, constructs the path for every $t$, and checks the rooted
rotations and the repair schedule. Its file \texttt{PaperVerification.lean}
states the bounds and the optimal exchange size. The cited archives
contain the earlier formal development and the rooted-path
certificate~\cite{archive,previous}.

\paragraph{Reproducibility.}
The accompanying script \texttt{anc/verify.py} uses only the Python
standard library. It reproduces the rooted-path enumeration and
replays the exchange and rotations for the parameters specified by
\texttt{--max-t}. The default is $0\leq t\leq 50$.

\paragraph{Author contributions and use of AI.}
Peiwei Wu and Qian Peng jointly formulated the research question, guided
the comparison of the two repair protocols, and contributed to writing
the manuscript. They used OpenAI Codex to help search the literature,
develop and check the constructions and proofs, formalize the results
in Lean~4, and draft and edit the text. The human review covered the
problem formulation and the statements of the principal results.
The detailed proofs and Lean code have not been checked in full by a
human.


\begin{thebibliography}{9}
\raggedright
\bibitem{kazazi} A. Kazazi, Connectivity of the reconfiguration graph of
Hamiltonian paths, 2026. \href{https://arxiv.org/abs/2610.05068}{arXiv:2610.05068}.
\bibitem{kuzman} B. Kuzman, On cubic rainbow domination regular graphs,
\emph{Discrete Appl. Math.} \textbf{373} (2025), 26--38.
\href{https://doi.org/10.1016/j.dam.2025.04.046}{doi:10.1016/j.dam.2025.04.046}.
\href{https://arxiv.org/abs/2410.10662}{arXiv:2410.10662}.
\bibitem{posa} L. P\'osa, Hamiltonian circuits in random graphs,
\emph{Discrete Math.} \textbf{14} (1976), 359--364.
\href{https://doi.org/10.1016/0012-365X(76)90068-6}{doi:10.1016/0012-365X(76)90068-6}.
\bibitem{shields} I.~B. Shields, \emph{Hamilton Cycle Heuristics in
Hard Graphs}, Ph.D. thesis, North Carolina State University, 2004.
\href{https://repository.lib.ncsu.edu/server/api/core/bitstreams/75d6521e-5170-41a4-a1f9-762a65b8b38f/content}{NC State University Libraries}.
\bibitem{previous} P. Wu and Q. Peng, Two-ended P\'osa rotations can get
stuck in cubic Cayley graphs, v1.0.0, 2026.
\href{https://doi.org/10.5281/zenodo.24621624}{doi:10.5281/zenodo.24621624}.
\bibitem{archive} P. Wu and Q. Peng, Linear edge-exchange cost after
P\'osa rotations in cubic Cayley graphs, v1.19.0, 2026.
\href{https://doi.org/10.5281/zenodo.24639140}{doi:10.5281/zenodo.24639140}.
\end{thebibliography}
\end{document}